\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\symd}{\mathbin{\triangle}}

\title{Alignment games with two fixed-size choices: the solution for every $k$}
\author{Vamshi Jandhyala}
\date{29 November 2026\\[2pt] \small Preprint v1, \href{https://doi.org/10.5281/zenodo.24664837}{doi:10.5281/zenodo.24664837}; \texttt{github.com/jvvk/mathematics}, tag \texttt{alignment-games-k-v1}}

\begin{document}
\maketitle

\begin{abstract}
In the alignment game of Gerum and Lidbetter with equal costs and penalties, a Hider and a Searcher each choose $k$
of $n$ locations, location $i$ has weight $c_i>0$, and the Searcher pays the weight of the symmetric difference of
the two sets. Gerum and Lidbetter solved the case $k=1$ and left the other cases open. We solve the game for every
$k$. Both players use \emph{two-level} strategies: there are levels $0\le s\le t$ such that the Searcher includes
location $i$ with probability $\frac12-\frac{t}{2c_i}$ when $c_i>t$, never when $s<c_i<t$, and always when $c_i<s$,
while the Hider includes it with probability $\frac12-\frac{s}{2c_i}$ when $c_i>t$ and never when $c_i<t$, with
leftover mass on the ties $c_i=s$ and $c_i=t$. The value is $\sum_i c_ix_i+kt$. Optimality is a complementary
slackness check; the levels exist because they are a saddle point of an explicit function of two real variables
that is convex in one and concave in the other. For $k\ge2$ a new behaviour appears: even with distinct weights the
Searcher may always search the cheapest locations. Existence of the levels and optimality of the table, with each
tie remainder spread equally, are formalised in Lean.
\end{abstract}

\section{A game to try first}

Six locations have weights $6,6,6,6,6,1$. A Hider marks two of them; a Searcher, without seeing the marks, also
picks two. The Searcher pays the weight of every location picked by exactly one of the two players: an unmarked
location searched for nothing, or a marked one missed. How should the Searcher play?

Stop and try it before reading on. The cheap location looks irrelevant: the Hider would be foolish to mark it. Yet
the optimal Searcher \emph{always} searches it, and spends the other search on one of the five expensive locations
chosen uniformly at random. Against any two expensive marks this costs
\[
1+\tfrac25\cdot6+\tfrac35\cdot(6+12)=\tfrac{71}{5},
\]
and the Hider, marking two of the five expensive locations uniformly, forces the Searcher to pay at least $71/5$
whatever pair is searched. The reason is that the Searcher must spend exactly two searches. Parking one of them
where an empty search costs only $1$ is cheaper than risking a second empty search at a location of weight $6$.

With distinct weights this cannot happen when each player chooses a single location, the case solved by Gerum and
Lidbetter \cite[Theorem 11]{GL} (with tied weights it can: see Section~6). They introduced alignment games, solved most of their discrete variants, and wrote of the
variant in which both players choose $k$ locations that it ``turns out to be the most complex version of the game,
and we present here a solution only for $k=1$, leaving other cases for future work'' \cite[Section 5.2]{GL,GLjournal}.
This note gives the solution for every $k$.

\section{The game and the result}

Locations $[n]=\{1,\dots,n\}$ carry weights $c_i>0$, and $c(A)=\sum_{i\in A}c_i$. The Hider chooses
$H\in[n]^{(k)}$, the Searcher chooses $S\in[n]^{(k)}$, and the Searcher pays $c(S\symd H)$ to the Hider. By
complementation \cite[Lemma 8(i)]{GL} the game with $n-k$ has the same value and complementary optimal strategies,
so we take $1\le k\le n/2$. No ordering of the weights is needed.

For mixed strategies only the inclusion probabilities matter. Write $x_i=\Pr(i\in S)$ and $y_i=\Pr(i\in H)$, and
\[
a_i=c_i(1-2x_i),\qquad b_i=c_i(1-2y_i).
\]

\begin{theorem}\label{thm:main}
Let $1\le k\le n/2$ and $c_i>0$. There are levels $0\le s\le t$ and vectors $x,y\in[0,1]^n$ with
$\sum x_i=\sum y_i=k$ of the following form:

\begin{center}
\begin{tabular}{lcc}
\toprule
location & Hider $y_i$ & Searcher $x_i$\\
\midrule
$c_i>t$ & $\frac12-\frac{s}{2c_i}$ & $\frac12-\frac{t}{2c_i}$\\[3pt]
$c_i=t$ & in $\bigl[0,\frac12-\frac{s}{2t}\bigr]$ & $0$\\[3pt]
$s<c_i<t$ & $0$ & $0$\\[3pt]
$c_i=s$ & $0$ & in $[0,1]$\\[3pt]
$c_i<s$ & $0$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

\noindent(when $s=t$ the rows $c_i=t$ and $c_i=s$ merge, with $y_i=0$ and $x_i\in[0,1]$). For any such levels and
vectors, every mixed strategy on $k$-sets with marginals $x$ is optimal for the Searcher, every one with marginals
$y$ is optimal for the Hider, and such mixed strategies exist. The value is
\[
V=\sum_i c_ix_i+kt=\sum_i c_iy_i+c(\{c_i<s\})+\bigl(k-|\{c_i<s\}|\bigr)s .
\]
\end{theorem}

In words: both players put ``level'' probabilities on the expensive locations, the middle band is never used,
and the Searcher always searches the locations cheaper than $s$. Figure~\ref{fig:levels} shows an example in which
every band is present.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=4.2cm]
  \foreach \c/\xx/\yy [count=\j] in {10/0.3/0.4, 6/0.1667/0.3333, 6/0.1667/0.3333, 6/0.1667/0.3333,
                                     5/0.1/0.3, 5/0.1/0.3, 3/0/0, 1/1/0} {
    \fill[blue!55] (\j-0.38,0) rectangle (\j-0.02,\xx);
    \fill[red!55]  (\j+0.02,0) rectangle (\j+0.38,\yy);
    \node[below] at (\j,0) {\small $\c$};
  }
  \draw (0.4,0) -- (8.6,0);
  \draw[->] (0.4,0) -- (0.4,1.08) node[left] {\small prob.};
  \foreach \v in {0.5,1} \draw (0.35,\v) -- (0.45,\v) node[left,xshift=-3pt] {\small $\v$};
  \draw[dashed] (6.5,-0.12) -- (6.5,1.05); \draw[dashed] (7.5,-0.12) -- (7.5,1.05);
  \node at (3.5,1.0) {\small $c_i>t=4$: levels};
  \node at (7.0,0.78) {\small middle};
  \node at (8.05,1.13) {\small $c_i<s=2$};
  \fill[blue!55] (1.0,0.86) rectangle (1.3,0.9); \node[right] at (1.3,0.88) {\small Searcher $x_i$};
  \fill[red!55]  (1.0,0.78) rectangle (1.3,0.82); \node[right] at (1.3,0.80) {\small Hider $y_i$};
  \node[below] at (4.5,-0.1) {\small weights $c_i$};
\end{tikzpicture}
\caption{Optimal marginals for weights $10,6,6,6,5,5,3,1$ and $k=2$: levels $s=2$, $t=4$, value $16$. On the six
locations above $t$ the Searcher plays $\frac12-\frac{4}{2c_i}$ and the Hider $\frac12-\frac{2}{2c_i}$; nobody
uses the location of weight $3$; the Searcher always searches the location of weight $1$.}
\label{fig:levels}
\end{figure}

\section{Only the inclusion probabilities matter}

\begin{lemma}\label{lem:marg}
If the Searcher uses a mixed strategy with marginals $x$ and the Hider a pure set $H$, the expected payoff is
$\sum_ic_ix_i+\sum_{i\in H}a_i$. Symmetrically, a mixed Hider strategy with marginals $y$ against a pure $S$ gives
$\sum_ic_iy_i+\sum_{i\in S}b_i$.
\end{lemma}

\begin{proof}
$c(S\symd H)=\sum_ic_i(\mathbf 1_S(i)+\mathbf 1_H(i)-2\,\mathbf 1_S(i)\mathbf 1_H(i))$; take expectations in $S$. \qedhere
\end{proof}

So $x$ guarantees $\sum c_ix_i+T_k(a)$, where $T_k$ is the sum of the $k$ largest entries, and $y$ guarantees
$\sum c_iy_i+B_k(b)$, with $B_k$ the sum of the $k$ smallest. Reducing a subset game to marginals is standard in
security and hide-and-seek games \cite{KCP,DR,BD}. In particular the game is a special case of the catcher-evader
games of Li, Conitzer and Korzhyk \cite{LCK} (resource totals $k$, site capacities $1$, per-site utility
$\pm c_i(x_i+y_i-2x_iy_i)$), whose threshold form of best responses is the certificate of Lemma~\ref{lem:cert} and
whose algorithm computes equilibria numerically. What is new here is the explicit solution: the two-level form of
the optimal strategies, the value, and the existence of the levels.

\begin{lemma}\label{lem:round}
Every $x\in[0,1]^n$ with $\sum x_i=k$ is the marginal vector of a probability distribution on $[n]^{(k)}$.
\end{lemma}

\begin{proof}
Induction on the number of coordinates strictly between $0$ and $1$. If there are none, $x$ is the indicator of a
$k$-set. Otherwise there are at least two, $i\ne j$, since one fractional coordinate cannot make the sum an
integer. Move along $e_i-e_j$ in both directions until a coordinate reaches $0$ or $1$: this writes $x$ as a convex
combination of two vectors with the same sum and fewer fractional coordinates (pipage rounding \cite{AS}). \qedhere
\end{proof}

\section{The two-level strategies are optimal}

\begin{lemma}[certificate]\label{lem:cert}
Suppose $x,y\in[0,1]^n$, $\sum x_i=\sum y_i=k$, and for some $t,s$: $y_i=1$ where $a_i>t$, $y_i=0$ where $a_i<t$,
$x_i=0$ where $b_i>s$ and $x_i=1$ where $b_i<s$. Then every Hider $k$-set earns at most $E(x,y)$ against $x$, and
every Searcher $k$-set pays at least $E(x,y)$ against $y$, where $E(x,y)=\sum_ic_i(x_i+y_i-2x_iy_i)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:marg}, the payoff of $H$ against $x$ minus $E(x,y)$ is
$\sum_ia_i(\mathbf 1_H(i)-y_i)=\sum_i(a_i-t)(\mathbf 1_H(i)-y_i)$, since both $\mathbf 1_H$ and $y$ sum to $k$.
Each term is $\le0$: if $a_i>t$ then $y_i=1\ge\mathbf 1_H(i)$, and if $a_i<t$ then $y_i=0\le\mathbf 1_H(i)$.
The Searcher side is the same with $(b,s,x)$. \qedhere
\end{proof}

\begin{proof}[Proof of optimality in Theorem~\ref{thm:main}]
Check the hypotheses of Lemma~\ref{lem:cert} row by row. Against $x$: $a_i=t$ when $c_i>t$; $a_i=c_i=t$ when
$c_i=t$ (if $s<t$); $a_i=c_i<t$ in the middle band; $a_i\le c_i\le s\le t$ when $c_i\le s$. So no $a_i$ exceeds
$t$, and the Hider's $y$ vanishes wherever $a_i<t$ (when $s=t$ the tie row has $y_i=0$). Against $y$: $b_i=s$ when
$c_i>t$; $b_i=t(1-2y_i)\ge s$ when $c_i=t$ and $s<t$, using $y_i\le\frac12-\frac s{2t}$, and there $x_i=0$ (when $s=t$ this row is the row $c_i=s$ below, with $y_i=0$); $b_i=c_i>s$ in
the middle band, where $x_i=0$; $b_i=c_i=s$ when $c_i=s$; $b_i=c_i<s$ when $c_i<s$, where $x_i=1$. Lemmas
\ref{lem:cert} and \ref{lem:round} give optimal mixed strategies for both players. Finally
$E(x,y)=\sum c_ix_i+\sum a_iy_i=\sum c_ix_i+kt$, because $y$ lives where $a_i=t$; the second formula for $V$ is
the same computation with $b$. \qedhere
\end{proof}

\section{The levels exist}

Write $u^+=\max(u,0)$ and
\[
\varphi(t)=\sum_i\frac{(c_i-t)^+}{2c_i},\qquad
h_>(s,t)=\sum_{c_i>t}\Bigl(\frac12-\frac s{2c_i}\Bigr),\qquad
h_\ge(s,t)=\sum_{c_i\ge t}\Bigl(\frac12-\frac s{2c_i}\Bigr).
\]
For $0\le s\le t$ the table can be filled with sums $k$ exactly when
\begin{equation}\label{eq:levels}
\text{(H)}\quad h_>(s,t)\le k\le h_\ge(s,t),\qquad
\text{(S)}\quad \#\{c_i<s\}\le k-\varphi(t)\le\#\{c_i\le s\}:
\end{equation}
the Hider's level mass on $\{c_i>t\}$ is $h_>(s,t)$ and the rows $c_i=t$ can absorb up to
$h_\ge-h_>$; the Searcher's level mass is $\varphi(t)$, the locations below $s$ take $\#\{c_i<s\}$, and the ties
at $s$ take up to $\#\{c_i=s\}$. Spreading each remainder equally over its tie row gives valid entries.

\begin{lemma}\label{lem:exist}
For $1\le k\le n/2$ there are $0\le s\le t$ satisfying \eqref{eq:levels}.
\end{lemma}

\begin{proof}
If $2k=n$ take $s=t=0$. Let $2k<n$, $M=c([n])$, and on $[0,M]^2$ define
\[
\Psi(t,s)=k(s+t)-\sum_i(s-c_i)^+ +\sum_i\frac{(c_i-t)^+(c_i-s)^+}{2c_i}.
\]
For fixed $s$, $\Psi$ is convex in $t$: each term is a nonnegative multiple of $(c_i-t)^+$. For fixed $t$, put
$\alpha_i=(c_i-t)^+/(2c_i)\in[0,\frac12]$; then the $i$th terms equal
$-\alpha_i(s-c_i)-(1-\alpha_i)(s-c_i)^+$, so $\Psi$ is concave in $s$. It is continuous, so by Sion's minimax
theorem \cite{Sion,Komiya} it has a saddle point: $t^*$ minimises $\Psi(\cdot,s^*)$ and $s^*$ maximises
$\Psi(t^*,\cdot)$. With $w_i(u)=(c_i-u)^+/(2c_i)$, comparing $\Psi$ with its values at $t^*\pm\varepsilon$ and
$s^*\pm\varepsilon$ for small $\varepsilon>0$ (each $(\cdot)^+$ is linear on a short enough one-sided interval)
gives
\begin{align*}
&t^*<M\ \Rightarrow\ \textstyle\sum_{c_i>t^*}w_i(s^*)\le k, &&t^*>0\ \Rightarrow\ k\le\textstyle\sum_{c_i\ge t^*}w_i(s^*),\\
&s^*<M\ \Rightarrow\ k\le\#\{c_i\le s^*\}+\textstyle\sum_{c_i>s^*}w_i(t^*), &&s^*>0\ \Rightarrow\ \#\{c_i<s^*\}+\textstyle\sum_{c_i\ge s^*}w_i(t^*)\le k.
\end{align*}
\emph{The saddle point has $s^*\le t^*$.} Otherwise $s^*>0$. If $t^*=0$, the last inequality reads
$\#\{c_i<s\}+\frac12\#\{c_i\ge s\}\le k$, so $n/2\le k$, a contradiction. If $t^*>0$, compare term by term:
$\mathbf 1_{c_i\ge t}\,w_i(s)\le\mathbf 1_{c_i<s}+\mathbf 1_{c_i\ge s}\,w_i(t)$, strictly when $c_i>s$ (as $t<s$).
The second and fourth inequalities then give $k<k$ if some $c_i>s^*$, and $k\le0$ otherwise.

With $s^*\le t^*$: $w_i(s)=\frac12-\frac s{2c_i}$ whenever $c_i\ge t\ge s$, and
$\sum_{c_i\ge s}w_i(t)=\sum_{c_i>s}w_i(t)=\varphi(t)$ because the omitted terms vanish. So the four inequalities
are (H) and (S). The boundary cases hold directly: at $t^*=M$, $h_>=0$; at $t^*=0$ also $s^*=0$ and
$h_\ge=n/2\ge k$; at $s^*=0$, $\varphi(t)\le h_>(0,t)\le k$; at $s^*=M$, $\#\{c_i\le M\}=n\ge k$. \qedhere
\end{proof}

\section{Explicit forms and the case $k=1$}

Write $H_\ell=\sum_{i\le\ell}1/c_i$ for weights sorted decreasingly, $\ell=\#\{c_i>t\}$ and $j=\#\{c_i<s\}$.
If neither level equals a weight, the tie rows are empty and the two sums in Theorem~\ref{thm:main} read
$\frac\ell2-\frac s2H_\ell=k$ and $\frac\ell2-\frac t2H_\ell+j=k$, so
\[
s=\frac{\ell-2k}{H_\ell},\qquad t=\frac{\ell-2k+2j}{H_\ell},\qquad
V=\tfrac12\,c([\ell])+(c_n+\dots+c_{n-j+1})-\frac{(\ell-2k)(\ell-2k+2j)}{2H_\ell}.
\]
Otherwise at least one level sits on a weight and the matching tie row absorbs the remainder. Both levels can sit on
weights, or only one: for weights $72,36,30,24,20,18,3$ and $k=2$, conditions (H) and (S) force $t=18$ and allow any
$s\in[6,9]$, and $V=85$. In particular, if $(n-2k)/H_n\le c_n$, then $s=t=(n-2k)/H_n$ (with $j=0$), the two
players use the same marginals, and $V=\frac12c([n])-\frac{(n-2k)^2}{2H_n}$. For $k=1$ this is Case~1 of
\cite[Theorem 11]{GL}. Equal weights $c_i=1$ give $V=2k(n-k)/n$, the value of uniform $k$-sets.

For $k=1$ and distinct weights, $j=0$: if $j=1$ the Searcher's whole mass sits on the cheapest location, so
$\varphi(t)=0$ and no weight exceeds $t$, and the Hider's mass $1$ would have to fit on the single location of weight
$t$, where $y_i\le\frac12$. With ties $j=1$ can occur, already for $k=1$: for weights $10,10,10,1$ the levels $s=2$,
$t=10$ give $x=(0,0,0,1)$, $y=(\frac13,\frac13,\frac13,0)$ and $V=11$, in agreement with \cite[Theorem 11]{GL}. For
$k\ge2$ the Searcher may need $j\ge1$ locations searched with certainty even when all weights are distinct, as in
Section~1 after a small perturbation of the weights, and the two levels are coupled: the Hider's ties sit at the
Searcher's level $t$ and the Searcher's at the Hider's level $s$.

\begin{remark}
With ties the levels need not be unique (for weights $3,3,3,1,1,1,1$ and $k=1$, $s=1$ with any $t\in[1,3]$
works); the value is. If the two players choose sets of different sizes, the same table does not always give a
solution, so that variant needs more structure.
\end{remark}

\section*{Verification and AI use}

\texttt{verify/certificate.py} (standard library only) solves the level conditions exactly for 3000 random weight
vectors with $n\le11$, ties included, and every $1\le k<n$ (16\,412 instances, $k>n/2$ by complementation), and
checks in rational arithmetic that the two best-response guarantees agree, together with the examples above.
\texttt{verify/independent\_check.py} rechecks the theorem by its own route, including every weight vector with
entries in $\{1,\dots,5\}$ and $n\le10$, the formulas of Section~6 when they apply (the full-support case and the
case of both levels between weights), the source's value for $k=1$, and full payoff-matrix linear programs for
$n\le7$. The Lean formalisation (\texttt{lean/}) proves, for every $n$ and $k\le n/2$, that levels satisfying (H)
and (S) exist (Lemma~\ref{lem:exist}, with Mathlib's Sion theorem), that the table with each tie remainder spread
equally is realised by mixed strategies (Lemma~\ref{lem:round}) that are optimal with value $\sum_ic_ix_i+kt$, and
the case $k\ge n/2$ by complementation, using only the standard axioms. It does not cover arbitrary tie allocations,
the second value formula or Section~6. The proof was found by Claude (Anthropic), which also wrote the
Lean formalisation and the certificate; Codex (OpenAI) searched for prior work, checked the proof independently and
wrote the independent check. The author takes responsibility for the content.

\end{document}